\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\Rn}{\mathbb R^n}
\newcommand{\BV}{\mathrm{BV}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\cS}{\mathcal S}
\newcommand{\eps}{\varepsilon}
\newcommand{\ds}{D^{s}}
\newcommand{\loc}{\mathrm{loc}}
\title[The metric approximation property of $\BV$]
{The metric approximation property of $\BV(\Rn)$}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{22, December 2026}
\begin{document}

\begin{abstract}
We show that $\BV(\Rn)$ has the metric approximation property for its
usual norm. This answers a question of Figiel, Johnson and Pe\l czy\'nski.
The approximating contractions can be chosen to have smooth compactly
supported coefficient functions. We first pass from an operator norm
estimate to an estimate with respect to a given measure on the unit ball.
Alberti's rank-one theorem then allows us to use operators of rank at most
two on thin rectangles.
\end{abstract}
\maketitle

\section{Introduction}

We work over $\F=\R$ or $\mathbb C$. Recall that a Banach space $X$ has
the \emph{metric approximation property} if for every compact subset $L$
of $X$ and every $\eps>0$ there is a finite-rank operator $T$ on $X$ such
that $\|T\|\leq 1$ and
\[
                  \sup_{x\in L}\|Tx-x\|<\eps.
\]
Equivalently, one can take $L$ to be a finite subset of $B_X$.

Let $E=\BV(\Rn)$ be the space of all $u\in L^1(\Rn,\F)$ whose
distributional gradient $Du$ is a finite $\F^n$-valued measure. We endow
$E$ with the norm
\[
               \|u\|=\|u\|_1+|Du|(\Rn),
\]
where the variation is taken with respect to the Euclidean norm.
Alberti, Cs\"ornyei, Pe\l czy\'nski and Preiss \cite{ACPP} proved that $E$
has the bounded approximation property. In fact, the operators in their
proof are projections. Figiel, Johnson and Pe\l czy\'nski asked in
\cite[Problem~6.8]{FJP} whether $E$ has the metric approximation property.
We give an affirmative answer.

\begin{theorem}\label{main}
Let $n\geq 1$, $f_1,\ldots,f_m\in\BV(\Rn)$ and $\eps>0$. There is a
contraction $T$ on $\BV(\Rn)$ of the form
\begin{equation}\label{finite}
       Tu=\sum_{j=1}^k\left(\int_{\Rn} u\varphi_j\dd x\right)v_j,
       \qquad \varphi_j\in C_c^\infty(\Rn),\quad v_j\in\BV(\Rn),
\end{equation}
such that $\|Tf_i-f_i\|<\eps$ for $1\leq i\leq m$.
\end{theorem}

Write $Du=\nabla u\dd x+\ds u$ for the Lebesgue decomposition of $Du$.
Convolution with an approximate identity takes care of the first term.
The difficulty with the second one is already apparent for the
characteristic function of a ball. Its gradient is singular to the
gradient of every smooth function.

We will use two observations. First, once the $f_i$ are fixed, it suffices
to control the average of $\|Tu\|$ for one prescribed distribution of
$u$ in the unit ball. The operator may depend on the distribution.
Second, near almost every point for $\sum_i|\ds f_i|$, the gradients of
these $u$ have small tangential variation on average. This requires some
care since the individual variation measures need not be absolutely
continuous with respect to their average.

On a thin rectangle we replace $u$ by $a+b f_j$ for a suitable $j$.
The two coefficients are determined by two averages of $u$, one near
each of the large faces. The difference of the averages gives the
estimate for the variation. The two averages separately allow us to
join the replacement to a mollification of $u$.

\section{An estimate on the unit ball}

Put $K=B_E$ with the topology of $L^1_{\loc}(\Rn)$. By compactness of
the embedding of $\BV$ into $L^1$ on bounded cubes, a diagonal argument
and lower semicontinuity, $K$ is compact and metrizable. We refer to
\cite{AFP} for the standard facts about $\BV$ used below. Denote by
$\cS$ the linear space of operators of the form \eqref{finite}, without
the restriction on the norm, and by $\overline{\cS}$ its operator norm closure.

\begin{lemma}\label{separation}
Let $f_1,\ldots,f_m\in K$. Suppose that for every finite positive Borel
measure $\mu$ on $K$ and every $\delta>0$ there is $T\in\overline{\cS}$
such that
\[
   \max_i\|Tf_i-f_i\|<\delta,\qquad
   \int_K\|Tu\|\dd\mu(u)\leq\mu(K)+\delta.
\]
Then $(f_1,\ldots,f_m)$ belongs to the norm closure in $E^m$ of
$\{(Sf_1,\ldots,Sf_m): S\in\cS,\ \|S\|\leq 1\}$.
\end{lemma}

\begin{proof}
Otherwise, by separation and balancedness there are $x_i^*\in E^*$ with
\[
 \operatorname{Re}\sum_i x_i^*(f_i)>
 \sup_{S\in\cS,\ \|S\|\leq 1}\left|\sum_i x_i^*(Sf_i)\right|=:\alpha.
\]
Every $S\in\overline{\cS}$ is norm continuous on $K$ for the indicated
topology. Hence
\[
 S\longmapsto\big[(u,x^*)\longmapsto x^*(Su)\big]
\]
is an isometry of $\overline{\cS}$ into $C(K\times B_{E^*})$, where
$B_{E^*}$ has its weak$^*$ topology. By density the functional
$S\mapsto\sum_i x_i^*(Sf_i)$ still has norm $\alpha$ on
$\overline{\cS}$. Extend it by Hahn--Banach and represent the extension
by a measure of variation $\alpha$. Projecting its variation onto $K$
gives a positive measure $\mu$ of mass $\alpha$ such that
\[
   \left|\sum_i x_i^*(Sf_i)\right|\leq \int_K\|Su\|\dd\mu(u)
   \qquad(S\in\overline{\cS}).
\]
Apply the assumption for this $\mu$ and let $\delta$ tend to zero.
\end{proof}

Fix $f_1,\ldots,f_m\in K$ and a measure $\mu$ as in
Lemma~\ref{separation}. Put
\begin{equation}\label{measures}
 \nu=\mu+\sum_{i=1}^m\delta_{f_i},\qquad
 \lambda(B)=\int_K |Du|(B)\dd\nu(u),\qquad
 \sigma=\sum_{i=1}^m|\ds f_i|.
\end{equation}
In particular $\sigma\leq\lambda$ and $|Df_i|\leq\lambda$.
For a real unit vector $e$ let $P_e$ denote the orthogonal projection
onto $e^\perp$, extended complex linearly when necessary. We write
$D_e u=e\cdot Du$.

We record the measurability facts we need. The inclusion of $K$ into
$L^1(\Rn)$ is Borel, by restriction to increasing balls and extension by
zero. Also $u\mapsto Du$ is weak$^*$ continuous against $C_0$ test
functions, by approximation with smooth functions. Consequently
$u\mapsto\int g\dd Du$ is Borel for every bounded Borel function $g$,
by a monotone class argument. The same holds for $u\mapsto|M Du|(B)$
for every bounded Borel matrix field $M$ and Borel set $B$. Indeed, for
open $B$ one takes a supremum over a countable dense set of continuous
test fields in the unit ball of $C_0(B,\F^n)$, and then passes to Borel
sets. Thus \eqref{measures} defines finite Borel measures.

\begin{lemma}\label{directions}
For $\sigma$-almost every $z$ there are a real unit vector $e$ and
scalars $a_1,\ldots,a_m$, with $\max_i|a_i|>0$, such that, for
$B=B(z,r)$, as $r\downarrow 0$,
\begin{equation}\label{diff}
   \sum_i |Df_i-a_i e\lambda|(B)
    +\int_K |P_e Du|(B)\dd\nu(u)=o(\lambda(B)).
\end{equation}
\end{lemma}

\begin{proof}
Take a Lebesgue null Borel set $N$ carrying $\sigma$ on which
$d\sigma/d\lambda>0$. By Alberti's rank-one theorem \cite{Alberti}
applied to the tuple of the $f_i$ (to their real and imaginary parts in
the complex case), there are Borel functions $p:N\to S^{n-1}$ and
$a_i:N\to\F$ such that
\[
         Df_i\big|_N=a_i p\lambda\big|_N,\qquad
         \sum_i |a_i|>0\quad\lambda\text{-a.e. on }N.
\]
For instance, take $p$ in the direction of the first nonzero real row
of the density matrix.

We claim that for $\nu$-almost every $u$,
\begin{equation}\label{parallel}
                    (P_{p(\cdot)}Du)\big|_N=0.
\end{equation}
For each Borel $A\subset K$ take the Bochner integral
$u_A=\int_A u\dd\nu(u)$ in $L^1(\Rn)$. Testing against smooth functions
gives
\[
           Du_A(B)=\int_A Du(B)\dd\nu(u),\qquad |Du_A|\leq\lambda.
\]
In particular $u_A\in E$. Apply the rank-one theorem to
$(f_1,\ldots,f_m,u_A)$. On $N$ the variation of the derivative of
this tuple is equivalent to $\lambda|_N$. Indeed, all rows are absolutely
continuous with respect to $\lambda$ and at least one of the original
real rows is nonzero at $\lambda$-almost every point of $N$. The new
rows are therefore parallel to $p$ there. Thus
\[
 0=\int_{B\cap N} P_{p(x)}\dd Du_A(x)
  =\int_A\left(\int_{B\cap N} P_{p(x)}\dd Du(x)\right)\dd\nu(u).
\]
For each fixed $B$ this holds for every $A$. Taking $B$ in a countable
generating algebra and using uniqueness of finite measures proves
\eqref{parallel}.

Now take $e=p(z)$ and $a_i=a_i(z)$. By \eqref{parallel} the integral
in \eqref{diff} is bounded by
\[
 \lambda(B\setminus N)+
       \int_{B\cap N}\|P_{p(z)}-P_{p(x)}\|\dd\lambda(x).
\]
Apply the differentiation theorem with respect to $\lambda$ to
the indicator of $N$, to the projection field extended by zero off $N$,
and to the densities $dDf_i/d\lambda$. This gives \eqref{diff}.
\end{proof}

\section{Two averages on a rectangle}

In coordinates $(y,t)\in\R^{n-1}\times\R$ write $D'$ for the first
$n-1$ components of the gradient. We use the same notation after a
translation and an orthogonal change of coordinates. When $n=1$, the
horizontal factor is a singleton of mass one and $D'=0$. Throughout
this section $C$ denotes a constant depending only on $n$, which may
change from line to line.

Let $0<r,\rho\leq 1$, $0<\theta<1/2$ and $1\leq s\leq 2$. Put
\[
 Q_s=(-sr,sr)^{n-1}\times(-s\rho r,s\rho r),\qquad
 Q=Q_s=A\times I,\qquad H=Q_s\setminus Q_{s-\theta}.
\]
Take $\chi(y,t)=\zeta(y)\beta(t)$, where $\zeta\in C_c^\infty(A)$
and $\beta\in C_c^\infty(I)$ take values in $[0,1]$ and $\chi=1$ on
$Q_{s-\theta}$. We choose the usual smooth cutoffs with
\[
  |\nabla\zeta|\leq C/(\theta r),\qquad
  |\beta'|\leq C/(\theta\rho r).
\]
We take $\beta$ nondecreasing on the lower open end interval $I_-$
of length $\theta\rho r$ and nonincreasing on the upper one $I_+$ of
the same length. Put
\[
 Z=\int_A\zeta\dd y,\qquad
 M_\pm u=\frac1Z\int_{A\times I_\pm}u(y,t)\zeta(y)|\beta'(t)|\dd y\dd t.
\]
Both $M_\pm$ are averages, and integration by parts gives
\begin{equation}\label{averages}
             Z(M_+u-M_-u)=\int_Q \chi\dd D_tu.
\end{equation}

\begin{lemma}\label{glue}
If $w\in\BV(Q)$ and $M_-w=M_+w=0$, then
\begin{equation}\label{cuterror}
 \int_Q(\chi+|\nabla\chi|)|w|\dd x
 \leq C\left(\frac{|D'w|(Q)}{\theta\rho}
           +\rho|D_t w|(Q)+|D_t w|(H)\right).
\end{equation}
\end{lemma}

\begin{proof}
Set $W(t)=Z^{-1}\int_A\zeta(y)w(y,t)\dd y$. For every open interval
$J\subset I$ we have
\begin{align}
  |DW|(J)&\leq Z^{-1}|D_t w|(A\times J),\label{vertical}\\
  \int_{A\times J}|w(y,t)-W(t)|\dd y\dd t
       &\leq Cr |D'w|(A\times J).\label{horizontal}
\end{align}
The first inequality follows by testing in the $t$ variable.
For the second, apply the Poincar\'e inequality on almost every
horizontal slice and use the slicing theorem. Replacing the ordinary
mean by the weighted mean costs at most $1+|A|/Z\leq C$.

For $J=I_-,I_+$ or $I$ we have
\[
                  \|W\|_{L^\infty(J)}\leq |DW|(J).
\]
Indeed, $W$ has average zero for a probability density supported in
$J$, and the difference of any two Lebesgue values is bounded by the
variation on $J$. Apply \eqref{horizontal} with $J=I$ to estimate
the contribution of $w-W$ to the left hand side of \eqref{cuterror}.
It is at most $C|D'w|(Q)/(\theta\rho)$. We have
$\int_A|\nabla\zeta|\dd y\leq CZ/r$, since $\nabla\zeta$ is supported
on a set of measure at most $C\theta r^{n-1}$ and $Z\geq r^{n-1}$.
Using $|I|\leq 4\rho r$, we obtain
\[
 \int_Q(\chi+\beta|\nabla\zeta|)|W|\dd x
            \leq C\rho |D_t w|(Q)
\]
by \eqref{vertical}. Finally, $\int_{I_\pm}|\beta'|\dd t=1$, so that
\[
 \int_Q\zeta|\beta'||W|\dd x
     \leq Z\sum_\pm |DW|(I_\pm)\leq |D_t w|(H).
\]
This proves the assertion.
\end{proof}

We next choose the rectangles. The estimates on the variation of the
replacement will hold for every $u$. It is only in applying
Lemma~\ref{glue} that we need the measure on the unit ball.

\begin{proposition}\label{rect}
Let $0<\eta<1/2$. There are finitely many disjoint open rectangles $Q$
with cutoffs $\chi_Q$ as above and linear maps $L_Q:E\to\BV(Q)$ such
that $\chi_Q L_Q$, extended by zero, belongs to $\cS$ and
\begin{equation}\label{covered}
       \int_{\Rn}\left(1-\sum_Q\chi_Q\right)\dd\sigma
                   \leq\eta(1+\lambda(\Rn)).
\end{equation}
For each of these rectangles we have
\begin{align}
 \int_Q \chi_Q\dd|DL_Q u|
   &\leq(1+\eta)\int_Q\chi_Q\dd|Du|\qquad(u\in E),\label{bound}\\
 \sum_{i=1}^m |D(f_i-L_Q f_i)|(Q)
   &\leq\eta\lambda(Q),\label{goodtest}\\
 \int_K\int_Q(\chi_Q+|\nabla\chi_Q|)|u-L_Q u|\dd x\dd\nu(u)
   &\leq\eta\lambda(Q).\label{avgerror}
\end{align}
\end{proposition}

\begin{proof}
Fix $0<\rho,\gamma<1/4$ to be chosen in terms of $\eta$ and $n$, with
$\gamma\leq\eta$. We first explain the choice of scale. For
$\lambda$-almost every $z$ there are arbitrarily small $r>0$ with
\begin{equation}\label{doubling}
 0<\lambda(B(z,20\sqrt n\,r))\leq D\lambda(B(z,\rho r)),
       \qquad D=(20\sqrt n/\rho)^{n+1}.
\end{equation}
Indeed, on the support of $\lambda$, failure of this assertion gives
$\lambda(B(z,t))=O_z(t^{n+1})$ by iteration. The set of such points is
$\lambda$-null. To see this, restrict to a bounded set where the
constant and the threshold for $t$ are uniform, and cover it by
$O(t^{-n})$ balls of radius $t$ centred on the set.

Fix $z$ satisfying \eqref{doubling} along a sequence tending to zero
and satisfying Lemma~\ref{directions}. Use $z$ as the origin and $e$
as the last coordinate vector. Choose $j$ with $a_j\ne 0$ and put
$v=f_j/a_j$. Fix $0<\theta<1/2$ with $\theta D<\gamma$.
For each of the above radii $r\leq 1$ we have
\[
       \int_1^2\lambda(Q_s\setminus Q_{s-\theta})\dd s
                    \leq\theta\lambda(Q_2).
\]
Indeed, each point belongs to the shell for a set of parameters of
length at most $\theta$. We may choose $s\in[1,2]$ with
\begin{equation}\label{shell}
       \lambda(H)\leq\gamma\lambda(Q),\qquad\lambda(\partial Q)=0.
\end{equation}
Here $Q_s$ contains $B(z,\rho r)$ and the boundaries for different
$s$ are disjoint. We use $\chi=\chi_Q$ as above. Write $M=\lambda(Q)$.
All little-oh terms below are for $r\downarrow0$ along the chosen
sequence, with $z,\rho,\gamma,\theta$ fixed. By \eqref{diff} and
\eqref{doubling},
\begin{equation}\label{local}
 |Dv-e\lambda|(Q)+\sum_i |Df_i-a_i e\lambda|(Q)
             +\int_K |D'u|(Q)\dd\nu(u)=o(M).
\end{equation}

Put $d=\int_Q\chi\dd D_t v$. We have
\[
          d=\int_Q\chi\dd\lambda+o(M),\qquad
          \int_Q\chi\dd\lambda\geq (1-\gamma)M.
\]
In particular $d\ne0$ for all sufficiently small $r$. Define
\begin{equation}\label{replacement}
 b(u)=\frac{\int_Q\chi\dd D_tu}{d},\qquad
 L_Q u=M_-u+b(u)(v-M_-v).
\end{equation}
By \eqref{averages}, $M_\pm(u-L_Q u)=0$. Both coefficients are
integrals against smooth functions of compact support in $Q$,
so $\chi L_Q\in\cS$. Moreover,
\[
 \int_Q\chi\dd|DL_Q u|
  \leq \frac{\int_Q\chi\dd|Dv|}{|d|}\int_Q\chi\dd|Du|.
\]
By \eqref{local} the quotient tends to one, proving \eqref{bound}.
For each $i$, $b(f_i)=a_i+o(1)$, whence \eqref{goodtest} follows
from \eqref{local} and $|Dv|(Q)=M+o(M)$.

To prove \eqref{avgerror}, note that
\[
          \int_K |b(u)|\dd\nu(u)
         \leq \frac{\int_Q\chi\dd\lambda}{|d|}=1+o(1).
\]
Write $w_u=u-L_Q u$. As $b$ is continuous on $K$, the
measurability argument of Section~2 applies also to $Dw_u$ on $Q$.
By \eqref{local} and \eqref{shell},
\begin{align*}
 \int_K |D'w_u|(Q)\dd\nu(u)&=o(M),\\
 \int_K |D_t w_u|(Q)\dd\nu(u)&\leq 2M+o(M),\\
 \int_K |D_t w_u|(H)\dd\nu(u)&\leq 2\gamma M+o(M).
\end{align*}
For the last inequality use $|D_t v|(H)\leq\lambda(H)+o(M)$.
Lemma~\ref{glue} now bounds the left hand side of \eqref{avgerror} by
\[
                       2C(\rho+\gamma)M+o(M).
\]
Thus we first choose $\rho,\gamma$ with $2C(\rho+\gamma)<\eta$,
then $\theta$, and finally take $r$ sufficiently small. In particular
the factor $1/(\theta\rho)$ in \eqref{cuterror} only multiplies an
$o(M)$ term.

It remains to select finitely many rectangles. We have arbitrarily
small admissible rectangles centred at $\sigma$-almost every point.
Restrict the centres to a bounded subset of these good points
missing less than $\eta/2$ of $\sigma$. Successively choose a rectangle with parameter $r$ greater
than half the supremum of the remaining parameters and discard all
rectangles meeting it. If the selection is infinite, the selected
$r$ tend to zero by disjointness and the inner ball condition. Hence
every candidate is eventually selected or discarded.

A centre outside all the selected closures still has arbitrarily
small candidates avoiding any prescribed finite initial segment.
Each such candidate meets a later selected rectangle with parameter
at least half its own. As $Q_s\subset B(z,2\sqrt n\,r)$, the
distance between the two centres is at most $6\sqrt n\,r_Q$, where
$r_Q$ is the parameter of the selected rectangle. Thus the original
centre belongs to
\[
       \bigcup_{j\geq l} B(z_{Q_j},20\sqrt n\,r_{Q_j})
           \qquad\text{for every }l,
\]
where $Q_j$ are the selected rectangles and $z_{Q_j}$ their centres.
By \eqref{doubling} the measures of these balls sum to at most
$D\sum_Q\lambda(Q)<\infty$. The exceptional centres
therefore form a $\lambda$-null set, as do the selected boundaries.
The finite case follows from the same argument. Retain a finite
subfamily missing less than $\eta$ of $\sigma$. Since
$1-\chi_Q$ vanishes on $Q_{s-\theta}$, \eqref{shell} yields
\eqref{covered}.
\end{proof}

\section{Proof of Theorem~\ref{main}}

We can assume that $f_1,\ldots,f_m\in K$. Fix $\mu$ and use the
notation of \eqref{measures}. Choose the rectangles given by
Proposition~\ref{rect} for $0<\eta<1/2$. Write
\[
           h=1-\sum_Q\chi_Q,\qquad
           V u=\sum_Q\chi_Q L_Q u .
\]
Thus $0\leq h\leq 1$ and $V\in\cS$. Set
\[
       R(u)=\sum_Q\int_Q(\chi_Q+|\nabla\chi_Q|)|u-L_Q u|\dd x,
       \qquad M_0=\lambda(\Rn).
\]
Since $\nu$ contains the point masses at the $f_i$, \eqref{avgerror}
gives
\begin{equation}\label{rcontrol}
          \int_K R(u)\dd\mu(u)+\sum_i R(f_i)\leq\eta M_0 .
\end{equation}

Take a nonnegative smooth mollifier $\omega$ supported in the unit
ball, with integral one, and write $\omega_k(x)=k^n\omega(kx)$.
Choose $0\leq\xi\leq 1$ in $C_c^\infty(\Rn)$ equal to one on the
unit ball and set
\[
        S_k u(x)=\xi(x/k)(\omega_k*u)(x),\qquad
        T_k u=h S_k u+V u .
\]
For each $k$, $T_k\in\overline{\cS}$. Indeed, the map
\[
          y\longmapsto h(\cdot)\xi(\cdot/k)\omega_k(\cdot-y)
\]
is continuous with compact support and values in $W^{1,1}(\Rn)$.
A smooth partition of unity approximates it uniformly in that space
by sums $\sum_j\varphi_j(y)v_j$ with $\varphi_j\in C_c^\infty(\Rn)$.
The error in operator norm is bounded by the uniform error since
$\|u\|_1\leq\|u\|$.

For $u\in E$ we have $S_k u\to u$ in $L^1$ and
\begin{align}
  \limsup_k\int h\dd|DS_k u|&\leq\int h\dd|Du|,\label{smooth1}\\
  \limsup_k\int h\dd|DS_k u-Du|&\leq 2\int h\dd|\ds u|.\label{smooth2}
\end{align}
In fact the derivative falling on $\xi(\cdot/k)$ costs at most
$k^{-1}\|\nabla\xi\|_\infty\|u\|_1$. For any finite vector measure
$\tau$ we have
\[
     \int h|\omega_k*\tau|\dd x
       \leq\int(\check\omega_k*h)\dd|\tau|
       \longrightarrow\int h\dd|\tau|,
\]
where $\check\omega_k(x)=\omega_k(-x)$ and $h$ is uniformly continuous.
This proves \eqref{smooth1}. For \eqref{smooth2} use in addition
$\xi(\cdot/k)(\omega_k*\nabla u)\to\nabla u$ in $L^1$ and apply the
last estimate to $\ds u$.

The product rule gives
\begin{equation}\label{product}
 DT_k u=h DS_k u+\sum_Q\chi_Q DL_Q u+
          \sum_Q(L_Q u-S_k u)\nabla\chi_Q\dd x .
\end{equation}
All cutoffs are fixed when $k$ tends to infinity. In the last term
we can thus replace $S_k u$ by $u$ with error tending to zero in
variation. Also
\[
 \|T_k u-u\|_1\leq\|S_k u-u\|_1+
              \sum_Q\int_Q\chi_Q|L_Q u-u|\dd x .
\]
Using \eqref{smooth1}, \eqref{bound} and $h+\sum_Q\chi_Q=1$, we get
\[
     \limsup_k\|T_k u\|\leq\|u\|+\eta |Du|(\Rn)+R(u).
\]
For the fixed family of rectangles the operators $T_k$ are uniformly
bounded, by the product rule and $\sup_k\|S_k\|<\infty$.
Consequently, by the reverse Fatou inequality and \eqref{rcontrol},
\[
    \limsup_k\int_K\|T_k u\|\dd\mu(u)\leq\mu(K)+2\eta M_0.
\]

Finally subtract $Df_i=h Df_i+\sum_Q\chi_Q Df_i$ from
\eqref{product} for $u=f_i$. By \eqref{smooth2}, \eqref{goodtest},
\eqref{rcontrol} and \eqref{covered},
\begin{align*}
 \limsup_k\sum_i\|T_k f_i-f_i\|
  &\leq 2\int h\dd\sigma+
      \sum_Q\sum_i|D(L_Q f_i-f_i)|(Q)+\sum_i R(f_i)\\
  &\leq 2\eta(1+M_0)+2\eta M_0 .
\end{align*}
Since $M_0$ is independent of $\eta$, we may first take $\eta$ small
and then $k$ large. Lemma~\ref{separation} finishes the proof.
\hfill$\square$

\section*{Acknowledgments}

GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author's role was limited to providing the
prompts. The author contributed no original mathematical work or text.

\end{document}